\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}

\kiwititle{Ordinal coordinates for well-quasi-orders}{Every well-quasi-order is a countable union of better-quasi-orders}
\kiwiauthor
\date{January 1, 2027}

\begin{document}
\begin{abstract}
Every well-quasi-order, of any cardinality, is a countable union of better-quasi-orders. This proves the Abraham--Bonnet--Kubiś conjecture. On each piece of a countable partition, finitely many ordinal coordinates suffice to reflect the original order. To compare points introduced at different stages, we replace the later point by a countably directed lower set with the same trace on the earlier stage. Each replacement lowers the stage ordinal, so every point acquires a finite record. The construction works at singular cardinals as well.
\end{abstract}
\maketitle

\section{Introduction}

A countable order splits into countably many singletons. Can one still use just countably many pieces for an uncountable order and retain enough comparisons inside each piece? Abraham, Bonnet and Kubiś proposed that for a well-quasi-order one can ask each piece to be better-quasi-ordered. We prove their conjecture in ZFC.

A quasi-order is \emph{well-quasi-ordered} (wqo) if every infinite sequence
$(x_i)_{i\in\mathbb N}$ has $i<j$ with $x_i\le x_j$. A better-quasi-order (bqo) passes a stronger test, due to Nash-Williams~\cite{NW65,NW}. In place of a sequence, one tests arrays indexed by barriers.

Recall the barrier definition \cite[Definitions 4.1, 4.4, 4.7--4.8]{ABDP}. A barrier $B$ is an infinite antichain under inclusion of finite subsets of $\mathbb N$ such that every infinite subset $X$ of its base $\bigcup B$ has an initial segment $s(X)\in B$ in the increasing enumeration. This segment is unique. Put $X^-=X\setminus\{\min X\}$. Call $(s,t)$ a shift pair if $s=s(X)$ and $t=s(X^-)$ for some infinite $X\subseteq\bigcup B$. In such a pair $\min s<\min t$ and $s\setminus\{\min s\}$ is a proper initial segment of $t$, since otherwise $t\subseteq s$, contradicting the antichain condition. Conversely, for $s,t\in B$ satisfying these two conditions, take $X=s\cup t\cup\{n\in\bigcup B:n>\max t\}$. A quasi-order is bqo if every map from every barrier has a shift pair on which its values are nondecreasing.

Taking the barrier of singletons recovers the sequence test, so every bqo is wqo. The converse fails, as Rado’s order~\cite{Rado} shows. Its elements are pairs $(i,j)$ of natural numbers with $i<j$, ordered by
\[
(i,j)\le(k,l)\quad\Longleftrightarrow\quad
(i=k\text{ and }j\le l)\quad\text{or}\quad j<k.
\]
Indeed, in any infinite sequence either a first coordinate recurs infinitely often or some later first coordinate exceeds the first pair's second coordinate. Yet the map $\{i,j\}\mapsto(i,j)$ on the barrier of pairs is bad, since $(i,j)\not\le(j,k)$ when $i<j<k$. The next theorem shows that a countable partition always suffices.

\Needspace{12\baselineskip}
\begin{theorem}\label{ordinal} Every well-quasi-ordered poset $P$, of any cardinality, admits a partition into at most countably many sets $C$ on each of which there is a positive finite number $d=d(C)$ of ordinal coordinates
\[
 h_1,\dots,h_d:C\longrightarrow\mathrm{Ord}
\]
such that for $x,y\in C$,
\[
 \bigl(\forall j\in\{1,\ldots,d\},\ h_j(x)\le h_j(y)\bigr)
 \quad\Longrightarrow\quad x\le_P y. \tag{1}\label{eq:ord1}
\]
In particular every well-quasi-order is a countable union of better-quasi-orders.
\end{theorem}

Pouzet asks, after Conjecture~40 in~\cite{AP}, whether a wqo can be split into countably many pieces admitting finite-dimensional weakenings. The coordinates in~\eqref{eq:ord1} answer this question. They jointly reflect order but need not preserve it. Indeed the tuple map is injective by antisymmetry. Order the tuples lexicographically with each coordinate in turn as the first coordinate. These are well-orders, and their intersection is exactly coordinatewise comparison. Conversely, taking ranks in such well-orders gives the coordinates in~\eqref{eq:ord1}.

\subsection{The decomposition problem}

Pouzet and Sauer \cite[Problem 1.8 and reference 4]{PS} credit the decomposition question to Bonnet in a December 2004 private communication. It appears as question (1) in Abraham’s contribution to Oberwolfach Report 55/2005 \cite{A} and as the first of two conjectures in \cite[p.~5 of the arXiv version]{ABK}. The second asks about generators of poset algebras, a different problem.

Pouzet and Sauer~\cite[Theorem 1.6]{PS} proved that every wqo interval order is bqo. By Abraham's theorem~\cite{chains}, a wqo is a countable union of chains whenever the rank of the empty antichain in the poset of antichains ordered by reverse inclusion is less than $\omega_1^2$. The conjecture holds in this case since each chain is well-ordered and hence bqo, as noted by Assous and Pouzet~\cite[\S5]{AP}.

As Abraham and Pouzet~\cite[p.~1386]{chaincover} observed, the conjecture implies that every $\omega$-indivisible wqo is bqo. Here $\omega$-indivisible means that the order embeds into some piece of each countable partition of itself. Such an order embeds into one of the bqo pieces given by Theorem~\ref{ordinal} and is therefore bqo itself, since every suborder of a bqo is bqo.

Abraham, Bonnet and Pouzet~\cite{ABDP} studied closure properties of countable unions of bqos, also called $\sigma$-bqos. As observed in~\cite[Observation 5.3]{ABDP}, if the cardinality has countable cofinality, the decomposition already follows from the result for smaller orders by taking a countable increasing union.

We prove the coordinate statement directly, even at singular cardinals. Cardinal induction supplies coordinates inside small layers but does not compare points in different layers. We therefore attach to each new point an older object one level higher, a countably directed lower set recording exactly which earlier points lie below it. Each step decreases an ordinal, so this record is finite. We first explain how to use such a record.

\subsection{Why the coordinates suffice}

\begin{proposition}\label{pieces}
Every piece admitting ordinal coordinates as in~\eqref{eq:ord1} is bqo in the inherited order.
\end{proposition}
\begin{proof}

Suppose that a piece $C$ admits a bad map $f:B\to C$ from a barrier. For every infinite $X\subseteq\bigcup B$ there must be a coordinate $j$ with
\[
 h_j(f(s(X)))>h_j(f(s(X^-))).
\]
Color $X$ by the first such $j$. This is a finite continuous coloring, since the decision uses only finitely many initial entries. By the infinite Ramsey theorem for open sets \cite{GP}, there is an infinite subset of the base on all of whose infinite subsets this coordinate is fixed. Indeed, identify the base in order with $\mathbb N$ and successively thin to decide each of the finitely many open color classes. Repeatedly deleting the least element now gives an infinite strict descent of ordinals, impossible. \end{proof}

For a quasi-order pass first to the quotient by mutual comparability ($x\sim y$ iff $x\le y$ and $y\le x$). The quotient is a wqo poset; pull back its pieces and their coordinates. Implication~\eqref{eq:ord1} still holds, so Proposition~\ref{pieces} applies to each preimage.

\section{Iterating countably directed lower sets}

For a poset $Q$ write $\mathcal D(Q)$ for the nonempty lower sets $I$ in $Q$ such that every countable subset of $I$ has an upper bound \emph{in} $I$. Order $\mathcal D(Q)$ by inclusion. Countable here includes finite.

\begin{lemma}\label{lower} If $Q$ is wqo, then $\mathcal D(Q)$ is wqo, and for infinite $Q$ its cardinality is at most $|Q|$.

\end{lemma}
\begin{proof} If $I_0,I_1,\ldots$ is a bad sequence in $\mathcal D(Q)$, choose $x_{ij}\in I_i\setminus I_j$ for each $i<j$. Within $I_i$ take a common upper bound $x_i$ of all $x_{ij}$ with $j>i$. Then $x_i\not\le x_j$ for $i<j$, since otherwise $x_{ij}\le x_j\in I_j$. This is impossible. The size estimate follows because the complement of any lower set of a wqo is generated upwards by finitely many minimal elements: well-foundedness gives the generators and the antichain condition gives finiteness. Thus a lower set is determined by a finite subset of $Q$, and there are only $|Q|$ such subsets when $Q$ is infinite. \end{proof}

The proof uses countable directedness to bound the entire row $(x_{ij})_{j>i}$ in $I_i$. Ordinary directedness guarantees bounds only for finite subsets. For a related transfinite construction, Pakhomov and Soldà~\cite[Definition~2.2 and Theorem~3.3]{PaSo} show that a quasi-order is bqo if and only if every stage of their hierarchy of iterated ideals is wqo.

Starting with $P_0=P$, put $P_{n+1}=\mathcal D(P_n)$ for $n<\omega$. By Lemma~\ref{lower} all these posets are wqo. We work with levels kept distinct, so a member of $P_{n+1}$ is viewed as a subset of $P_n$ regardless of any accidental coincidences of underlying sets.

\section{Small closed families and the projection}

Write $\uparrow_n F$ for the upward closure of $F$ in $P_n$. A family $S=(S^n)_{n<\omega}$ with $S^n\subseteq P_n$ is \emph{closed} under the following fixed rules. For every $n$ and finite $F\subseteq S^n$, including $F=\varnothing$, put
\[
 D=P_n\setminus{\uparrow_n}F.
\]
\begin{itemize}
\item If $D\in P_{n+1}$, require $D\in S^{n+1}$.
\item If $D$ is nonempty but not countably directed, require $W_{n,F}\subseteq S^n$, where $W_{n,F}\subseteq D$ is a prechosen countable subset having no upper bound in $D$.
\item For $D=\varnothing$ there is no requirement.
\end{itemize}

Choose these witnesses once for all levels and applicable finite sets. Any starting family of total size at most an infinite cardinal $\nu$ has a closed extension of total size at most $\nu$: at each step apply the rules to every current finite set on every level, and take the union after $\omega$ steps. At most $\nu$ instances each adding at most countably many objects occur per step. The union is closed since every premise uses only finitely many elements. Likewise the union of any nonempty increasing chain of closed families is closed.

\begin{lemma}\label{trace} For any closed family $S$, $n<\omega$ and $x\in P_n$, there exists $D\in S^{n+1}$ with
\[
 x\in D,\qquad D\cap S^n=({\downarrow_n}x)\cap S^n. \tag{2}\label{eq:ord2}
\]
\end{lemma}
\begin{proof} The set of $u\in S^n$ with $u\not\le x$ is upward closed \emph{relative to $S^n$}. Its set $F$ of minimal elements is finite and generates it there since $S^n$ is wqo. Now take the ambient lower set $D=P_n\setminus{\uparrow_n}F$. No $f\in F$ lies below $x$, so $x\in D$, and the relative generation gives the trace equality in~\eqref{eq:ord2}. If $D$ were not countably directed, the closure rule would put all of $W_{n,F}$ in $S^n$. Thus $W_{n,F}\subseteq D\cap S^n$, so every member is below $x$, an upper bound in $D$. This contradicts the choice of the witness. The first closure rule therefore gives $D\in S^{n+1}$. \end{proof}

For example, consider the new point $\omega_1$ in $\omega_1+1$. Suppose the old points form a nonempty countable family of countable ordinals with no last element. None of those old points has the same trace as $\omega_1$, since each misses some larger old point. At the next level the whole order, viewed as a lower set, has exactly the required trace. The lemma works even when the new point dominates only some of the old points. Restricting to countably directed lower sets allows the iteration to preserve well-quasi-ordering by Lemma~\ref{lower}.

\section{The coloring}

\begin{proof}[Proof of the coordinate assertion of Theorem~\ref{ordinal}]
We prove~\eqref{eq:ord1} by induction on the cardinality $\kappa$ of $P$. The at most countable case uses singleton pieces with one constant coordinate each. Let $\kappa$ be uncountable, identified with its initial ordinal. Each $P_n$ embeds in $P_{n+1}$ by $x\mapsto{\downarrow_n}x$. Thus all levels are infinite and Lemma~\ref{lower} bounds their sizes by $\kappa$. Enumerate the disjoint union of all levels in $\kappa$ steps.

Build an increasing continuous family $(S_\alpha)_{\alpha\le\kappa}$ of closed families. Start by closing the empty family; at each successor stage add the next object of the enumeration at its level and close; at a nonzero limit take the union. Then all levels are covered, and for every $\alpha<\kappa$ the total size of $S_\alpha$ is at most
\[
 \max(\aleph_0,|\alpha|)<\kappa.
\]
Indeed the closure estimate gives the successor step, and at a limit there are at most $|\alpha|$ earlier families each of size at most that displayed bound. No regularity of $\kappa$ is needed.

An object $x\in P_n$ has \emph{birth} the least $\gamma$ with $x\in S_\gamma^n$. This is zero or a successor $\alpha+1<\kappa$ by continuity. For each object of nonzero birth $\alpha+1$ choose, by Lemma~\ref{trace} applied to $S_\alpha$,
\[
 D_x\in S_\alpha^{n+1},\qquad x\in D_x,\qquad
 D_x\cap S_\alpha^n=({\downarrow_n}x)\cap S_\alpha^n.
\]
In particular $D_x$ has strictly earlier birth. For $x,y\in P_n$ of respective births $\alpha+1<\beta+1$ we have the crucial implication
\[
 D_x\subseteq D_y\quad\Longrightarrow\quad x\le_{P_n}y. \tag{3}\label{eq:ord3}
\]
Indeed $x\in D_x$ and $x\in S_\beta^n$, so inclusion puts $x$ in the trace of $D_y$ where its members are below $y$.

On every layer $S_{\alpha+1}^n\setminus S_\alpha^n$ use the cardinal induction hypothesis to choose a countable local coloring with ordinal coordinates as in~\eqref{eq:ord1} for each color. Give each element its local color number $k\in\mathbb N$ and record the positive dimension $d$ for this local piece. The local coloring and coordinates can be entirely different at different levels and stages. To make all these choices from sets, replace each local coordinate by its rank in its well-ordered range. These ranks are below $\kappa$, since each layer has size less than $\kappa$.

Now define colors at all levels simultaneously by recursion on birth.

\begin{itemize}
\item At birth zero assign distinct terminal colors within each level, possible since $S_0$ is countable.
\item At birth $\alpha+1$ assign the color consisting of the pair $(k,d)$ followed by the color of $D_x$ at the next level.
\end{itemize}

Colors are finite strings ending in a terminal symbol: an infinite continuation would strictly decrease birth ordinals forever. Thus there are only countably many colors, regardless of the ordinal lengths of the construction.

\par\smallskip\noindent\emph{Verification of the coordinates.} We induct on color length, simultaneously for all levels $n$, to verify~\eqref{eq:ord1} on every fixed color class. Terminal colors give singletons, for which one constant coordinate suffices. Consider a nonterminal color $(k,d)$ followed by a fixed shorter string $c$. The objects $D_x$ have color $c$ in $P_{n+1}$. By the length induction they have a common finite list of ordinal coordinates reflecting inclusion. We use these coordinates of $D_x$ as the first part of the list for $x$.

For the other $d$ coordinates, let $g_j(x)$ be the $j$-th local coordinate for $x$ in its birth layer $\alpha+1$. Use the pair
\[
 (\alpha,g_j(x))
\]
in lexicographic order, for each $1\le j\le d$. Each such coordinate is ordinal-valued after replacing the set of its possible pairs by the order type of that well-order.

Let $x,y$ of the same color have births $\alpha+1,\beta+1$, respectively. Suppose all resulting coordinates for $x$ are at most the corresponding ones for $y$. The second part gives $\alpha\le\beta$ for their birth indices because $d\ge1$. If $\alpha=\beta$, they have the same local color in the same layer and all local coordinates compare, so $x\le y$. If $\alpha<\beta$, the first part gives $D_x\subseteq D_y$, whence $x\le y$ by~\eqref{eq:ord3}. This proves~\eqref{eq:ord1}, in particular at level zero, and completes the cardinal induction. Proposition~\ref{pieces} and the remark following it give the decomposition for every well-quasi-order. \end{proof}

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
Both assertions of Theorem~\ref{ordinal} were checked with Lean 4.35.0 and Mathlib v4.35.0 (commit \texttt{56a00585}). The formalization uses Mathlib's \texttt{WellQuasiOrderedLE} and defines \texttt{BetterQuasiOrderedLE} using barriers and shift pairs as in Section~1. It proves Galvin's finite-prefix lemma, which gives the open-set Ramsey theorem used in Proposition~\ref{pieces}. In the namespace \texttt{KiwiLean.R190}, the proofs of \texttt{finite\_ordinal\_coloring\_of\_wqo} and \texttt{abk\_decomposition} include the passage to quasi-orders and use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The formalization omits the examples, the converse in the shift-pair characterization, the observation that every bqo is wqo and the remarks on dimension and $\omega$-indivisibility. The Lean sources accompany this paper in \path{anc/formalization/}. For replay instructions run \texttt{python3 anc/replay.py -h}.

\kiwideclarations{Archive}{the theorem}
  {OpenAI's GPT-6.3 Astra agents formalized the proof in Lean and drafted and revised the manuscript. Anthropic's Claude Fable 5.2 and Claude Opus 5.6 reviewed the arguments, checked the literature and replayed the Lean proof.}

\Needspace{26\baselineskip}

\end{document}